\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.03in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,fancyhdr}
\definecolor{ink}{HTML}{164E60}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Zhongpai Gao},pdftitle={A 13/15 half-plane for unitary Weil L-functions and signed Gaussian prime pairs}]{hyperref}
\allowdisplaybreaks
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathrm N}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\eps}{\varepsilon}
\newcommand{\p}{\mathfrak p}
\newcommand{\sfq}{\mathrm{sf}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\res}{\operatorname{Res}}
\newcommand{\cH}{\mathcal H}
\newcommand{\cM}{\mathcal M}
\newcommand{\cI}{\mathcal I}
\newcommand{\cE}{\mathcal E}
\newcommand{\cN}{\mathcal N}
\newcommand{\ol}{\overline}
\newcommand{\hh}{\tfrac12}
\newcommand{\ZZ}{\zeta_F^S}
\newcommand{\LL}{L_F^S}
\newcommand{\invM}{\frac{1}{2\pi\ii}}
\title{\vspace{-2.5em}\color{ink}A \(13/15\) half-plane for unitary Weil \(L\)-functions\\
and signed Gaussian prime pairs}
\author{Zhongpai Gao}
\date{17 December 2026}
\begin{document}
\maketitle
\begin{abstract}
From Hu's cubic theta estimates and finite-order Hecke ERH we
derive a zero-free half-plane \(\re s>13/15\) for continuous
unitary Hecke characters and finite-dimensional continuous unitary
Weil representations over number fields, with the exact norm poles.
For the fourth Gaussian harmonic the corresponding balanced cubic
form on prime pairs is \(O(X^{161/15})\).
One marked prime cancels the angular character in a local term.
The resulting prime sum and the finite numerator both admit
pointwise estimates. The moving denominator still has infinite
order. Detecting its zeros with a product of two polynomials
allows us to use unmarked second and fourth moments.
The critical line for this harmonic remains open.
\end{abstract}

\section{The integer and the analytic assertion}\label{sec:integer}
Let \(K=\Q(\ii)\), \(\lambda((z))=(z/|z|)^4\).
For \(X=2^j\), \(j\ge1\), let \(H=4X\) and \(D=2X^3\).
A sum over \(p\) in the following display runs over rational split primes
\(X<p<4X\). Choose \(z_p=a+\ii b\) of norm \(p\), and put
\[
 A_p=\re(z_p^4)=p^2-8a^2b^2,\qquad
 c_p=j\min\{2(p-X),4X-p\}A_p,\quad
 S_k=\sum_p c_pp^k,\quad c_0=-S_0 .
\]
These data are independent of the choice of associate and conjugate.
The Gaussian \(L\)-function is entire, with finite conductor \((1)\),
absolute conductor \(4\), and completion
\(\pi^{-s-2}\Gamma(s+2)L_K(s,\lambda)\).

\begin{thm}\label{thm:main}
With the inputs specified below, \(L_K(s,\lambda)\ne0\) for
\(\re s>13/15\). On every dyadic scale the balanced prime pairs satisfy
\begin{equation}\label{eq:main}
 0\le
 \underbrace{2HS_1^2-S_0(S_3-S_1)
 +\sum_{p>q}c_pc_q\big((p-q)^3-(p-q)\big)}_{\displaystyle \mathcal U(X)}
 \ll X^{161/15}.
\end{equation}
No logarithmic or \(\eps\)-loss is required in \eqref{eq:main}.
\end{thm}

\noindent
The saving from \(X^{11}\) is \(4/15\). The conversion for a
zero-free half-plane \(\re s>\beta\) is \(9+2\beta\).
The proof works for each fixed infinity type and each fixed finite
conductor. We state the resulting common bound separately.

\begin{thm}\label{thm:weil}
Under the same inputs, let \(k\) be any number field and \(r\)
a finite-dimensional continuous unitary representation of its
global Weil group \(W_k\). Normalize \(\nu_{k,t}=\N_k^{\ii t}\)
by ideal values \((\N\p)^{\ii t}\), \(t\in\R\).
For the finite-place \(L\)-function, with any fixed finite Euler
deletions \(S'\), the order throughout \(\re s>13/15\) is
\[
 \operatorname{ord}_s L_k^{S'}(s,r)=
 \begin{cases}
  -\dim\operatorname{Hom}_{W_k}(\nu_{k,t},r),& s=1+\ii t,\\
  0,&\re s\ne1 .
 \end{cases}
\]
Order is positive at a zero. In dimension one this covers every
continuous unitary Hecke character, including infinite order.
\end{thm}

For this family Hu obtained \(7/8\) \cite[Theorems 1.1--1.2]{hu}.
An earlier paper of the author \cite{gao} gave
\((777-\sqrt{1081})/852\). Liu \cite[Theorem 7.33]{liu}
gives \(0.873332637445905\ldots\), which corresponds to
\(10.74666527489\ldots\) on the pair scale.
The present argument does not use any of these endpoints.

\paragraph{Status and dependencies.}
This is an analytic deduction from named results. Write H for
Hu \cite{hu}, version 2. We use his arithmetic normalization and
theta identity (Propositions 3.1--3.2, Theorem 3.5, \S6.1),
additive Gram estimate (Proposition 3.8), marked reflected norm
(Lemma 4.8), and the \emph{unmarked} cases of Theorems 4.1 and 4.2,
including their test-function bounds. The Weil transfer uses
H, Lemma 9.1 and Proposition 9.2. We also use finite-order Hecke
ERH \cite{erh}. Equivalently, Dedekind ERH for all number fields
suffices by abelian factorization and Hecke holomorphy in the open strip.
The public checks in \cite{checks} concern the external input.
Local Lean checks cover isolated algebraic steps.
The analytic deduction has no independent formal verification.
The scale \(13/15\) already occurs as a limiting comparison in
analyses of the earlier finite-order method \cite{corner}.
The step here is to attain it for the angular denominators.
We rederive the length comparison, zero count, local estimates and
continuation. In particular, H, Proposition 6.3, is not invoked
outside its stated range.

\paragraph{Where the Gaussian relation enters.}
The two ideals over \(p\) have values \(z_p^4/p^2\) and
\(\ol{z_p}^4/p^2\). The pair of identities
\begin{equation}\label{eq:cm}
 \lambda((z_p))+\lambda((\ol{z_p}))=\frac{2A_p}{p^2},
 \qquad \lambda(\mathfrak a\mathfrak b)
   =\lambda(\mathfrak a)\lambda(\mathfrak b)
\end{equation}
ties the observed signs to a character on \emph{all} products.
In particular, reassigning signs at fixed norms while preserving
the two sign totals generally breaks the first identity.
Lift it to \(F=K(\zeta_{12})\) by
\(\psi=\lambda\circ\N_{F/K}\).
For \(p\equiv1\bmod 12\) the two primes above \((z_p)\)
each have \(\psi\)-value \(z_p^4/p^2\). For \(p\equiv5\bmod 12\)
there is one, of norm \(p^2\) and value \(z_p^8/p^4\).
Both cases enter the descent in Section~\ref{sec:principal}.
On a principal ideal \((\alpha)\) this is the fourth angular
power of \(\N_{F/K}\alpha\). For complex embeddings extending the
chosen embedding of \(K\), the two angular orders have magnitude
four with the same orientation. The calibrating character
\(\Lambda\) of H has orders of magnitude one. Hence
\(\vartheta=\ol\Lambda\,\ol G\,\psi\), with \(G\) the finite-order
correction of H (3.3), has a nonzero angular component as
required by the reflection.

At a marked exterior prime \(\p\), of norm \(Q\), the leading
nonconstant Euler term on the row \(u\) is
\(-\psi(\p)\ol{\chi_u(\p)}Q^{-s}\).
The mark on the entire theta index contributes \(\ol{\psi(\p)}Q^s\).
The product is \(-\ol{\chi_u(\p)}\), a finite-order coefficient.
We will estimate the error in this equality of leading terms
\emph{before} bounding the sum over \(\p\).
The only uses of finite-order ERH are for this prime sum and
the finite numerator. The denominator retains its angular type.

\section{A count for the angular denominators}\label{sec:count}

We use H's exterior ideals, with norm \(q_b=\N b\) and all
places in a fixed \(S\) excluded. Include in \(S\) the archimedean
places, primes over \(6\), and the fixed places of H, \S3.1,
including the conductors. The ring of \(S\)-integers is principal.
Use the allowed generators and fixed unit sectors of H, Proposition 3.1.
An exterior element \(u\) is represented modulo sixth powers of
\(S\)-units, with each exterior valuation between zero and five.
The symbol \(\chi_u(b)=\chi_b(u)\) is a finite-order Hecke character
with its original zeros at primes dividing \(u\). The only
principal row is \(u=1\). The conductor norm is \(O(q_u)\).
At a prime of valuation \(j\in\{1,\ldots,5\}\) its local order on
units is \(6/\gcd(6,j)\). Therefore
\[
             \xi_u=\psi\ol{\chi_u}
\]
has the same exterior ramification and conductor norm \(O(q_u)\).
Its fixed angular part rules out a norm-character pole.

Here and below constants may depend on the field, fixed characters,
fixed tests, and positive losses. Heights of variable twists will
be paid by fixed polynomials. A superscript \(S\) always deletes the
same fixed finite Euler factors.

\begin{lem}\label{lem:density}
For \(U\ge2,\ T\ge1,\ 1/2\le a\le1\) let \(N_U(a,T)\) count
rows \(U\le q_u<2U\) for which \(\LL(s,\xi_u)\) has a zero
\(\sigma+\ii\gamma\) with \(\sigma\ge a\) and \(|\gamma|\le T\).
For every \(\eps>0\) there is a fixed \(A\) such that
\begin{equation}\label{eq:count}
             N_U(a,T)\ll_\eps
               U^{1-\frac23(2a-1)+\eps}(2+T)^A .
\end{equation}
This counts each row once, regardless of the multiplicities or
spacing of its zeros.
\end{lem}

\begin{proof}
Write \(\delta=2a-1\). It suffices to consider \(T\le U\)
by the trivial count. Choose \(0<\eta<1/10\), to be made small in
terms of \(\eps\), and put \(R=U^{1-\eta}\).
The polynomials for a smooth annular test \(V\) are
\[
 M_u(D;V)=D^{-1/2}\sum_b\mu_F(b)\xi_u(b)V(q_b/D),\qquad
 S_u(N;V)=N^{-1/2}\sum_c\xi_u(c)V(q_c/N).
\]
For \(1\le D\ll R,\ 1\le N\le U^C\) with fixed \(C\), H gives
\begin{equation}\label{eq:mom}
 \sum_{u\asymp U}|M_u(D;V)|^2\ll U^{1+\eps_1},\qquad
 \sum_{u\asymp U}|S_u(N;V)|^4\ll U^{1+\eps_1}.
\end{equation}
Here \(u\asymp U\) refers to the norm range in the lemma.
In H, Theorem 4.1, take row exponent one, no prime factors and
\(r=\log D/\log U\le1-\eta/2\) for large \(U\). Both strict
inequalities hold. In H, Theorem 4.2, take \(q=0\), equal
ordinary lengths, no prime factors, and \(\kappa=1\).
Equation (4.5) there permits every fixed bounded range of lengths.
Specifically, the inverse moment has background \(\psi\) and
symbol \(\ol{\chi_u}\). Conjugate the ordinary polynomial with
its test, so that H's \(\omega_0=\ol\psi\) and the symbol is
\(\chi_u\). It belongs to H's set \(R_0\) by the angular type.
The only moving zeros are those of the displayed character.
All seminorms in \eqref{eq:mom} are of finite order.

For each counted row fix a zero \(\rho=\sigma+\ii\gamma\) as above.
Choose a smooth \(V_0\) on \([0,\infty)\), equal to one on
\([0,1]\) and zero on \([2,\infty)\). Put
\[
 C_u(s)=\sum_b \mu_F(b)\xi_u(b)q_b^{-s}V_0(q_b/R),\qquad
 Y_0=U^{C_0}.
\]
We recall the product step of \cite[\S8.2]{qrh}. In
\[
 \invM\int_{(2)}\widehat V_0(v)Y_0^v
          \LL(\rho+v,\xi_u) C_u(\rho+v)\dd v
\]
move to \(\re v=-1/4\). Our Mellin convention is
\(\widehat V(v)=\int_0^\infty V(x)x^v\dd x/x\).
The simple pole of \(\widehat V_0\) at zero is cancelled by the zero
of the Hecke function. There are no other poles in the move.
The usual fixed-degree strip bound is polynomial in
\(U(2+|\gamma|+|\im v|)\), by the functional equation and convexity.
The finite polynomial costs \(O(R^{3/4})\) on the new line.
Integration by parts in the Mellin transform of \(V_0'\)
gives arbitrary vertical decay. Fixing \(C_0\) sufficiently large
makes the integral \(o(1)\) uniformly for \(T\le U\).

On opening the original integral the ideal product \(bc\) has
weight \(V_0(q_bq_c/Y_0)\). Up to norm \(R\) the divisor sum
vanishes except for the unit ideal, which contributes one.
Inserting \(1-V_0(2q_bq_c/R)\) therefore leaves a sum of
modulus \(1+o(1)\). A smooth dyadic partition leaves
\(O((\log U)^2)\) pairs satisfying
\[
          D\ll R,\qquad DN\gg R,\qquad DN\ll Y_0 .
\]
On each pair split the product weight in the variable
\(q_bq_c/(DN)\) by logarithmic Fourier inversion, with a fixed
annular cutoff equal to one on the product of the supports.
Every fixed logarithmic derivative is uniformly bounded, since
each transition occurs at bounded normalized argument.
The Fourier densities are thus \(O_J((1+|\nu|)^{-J})\) for
every fixed \(J\). The two separated tests have the same factor
\(x^{-\sigma-\ii\gamma+\ii\nu}\) in normalized coordinates.
The inverse test also includes \(V_0(Dx/R)\).

For clarity let \(B_{u,D,N}(\nu)\) be the supremum of the absolute
product \(M_u S_u\) over the rectangle
\(\sigma\in[1/2,1],\ |\gamma|\le T\) for these fixed separated tests.
For any large \(J\) the preceding calculation gives on a counted row
\begin{equation}\label{eq:integrated}
 R^{\delta/2}\ll_J
    \sum_{D,N}\int_{\R}(1+|\nu|)^{-J}B_{u,D,N}(\nu)\dd\nu .
\end{equation}
Indeed the scalar is \((DN)^{1/2-\sigma}\ll R^{-\delta/2}\).
Apply the unit-interval Sobolev inequality in both parameters, on
\(O(1+T)\) boxes, separately to each polynomial in its respective
moment. Derivatives only insert bounded logarithms on the annuli.
Thus \eqref{eq:mom} holds for these separate suprema \(M_u^*,S_u^*\)
with a fixed polynomial in \(2+T+|\nu|\). For the set \(\mathcal A\)
of counted rows write \(n_*=\#\mathcal A\). Cauchy--Schwarz twice gives
\[
 \left(\sum_{u\in\mathcal A} B_{u,D,N}(\nu)\right)^4
 \le n_*\left(\sum_{u\in\mathcal A}(M_u^*)^2\right)^2
           \sum_{u\in\mathcal A}(S_u^*)^4
 \ll n_* U^{3+3\eps_1}(2+T+|\nu|)^{A_1}.
\]
Sum \eqref{eq:integrated} over \(\mathcal A\), insert the fourth
root of this bound and integrate with \(J>A_1+2\), chosen after
the moment orders. On taking fourth powers and cancelling one
count when \(n_*>0\), we obtain
\[
 n_*^3 R^{2\delta}\ll U^{3+3\eps_1}(2+T)^{A_1}(\log U)^8 .
\]
Take \(\eta,\eps_1\) sufficiently small to get \eqref{eq:count}.
\end{proof}

\section{The marked theta sum at equal lengths}\label{sec:direct}
To separate the scales in \eqref{eq:main} from the auxiliary ones,
write
\begin{equation}\label{eq:geometry}
       P=Z^{1/5},\qquad X_0=Y=Z^{2/5},\qquad h=4/5,
       \qquad C(s)=s-2/3 .
\end{equation}
Take a fixed nonnegative nonzero smooth annular \(W\) and H's
additive tests \(W_0,W_1\) from (6.2), with
\(\widehat W_0(0)=0\) for the additive Fourier transform and
\(\cM(1/6)\widehat W_1(1)\ne0\) for the Mellin transforms below.
Write \(P_G(t)=(2\sqrt\pi)^{-1}\exp(-(\log t)^2/4)\).
Use H (6.9) with one mark at the lengths \eqref{eq:geometry}.
\begin{equation}\label{eq:probe}
 \cI(Z)=\sum_{\p\notin S}W(Q/P)
     \left(\ol{\psi(\p)} I_{\psi;\p}(X_0,Y,ZQ)
              - Q^{-3/2} I_{\psi;1}(X_0/Q,Y/Q,Z)\right).
\end{equation}
To give the normalization, set \(R=\mathcal O_{F,S}\),
\(\Gamma=(R^\times)^6\) and \(T_0=\{t\in F_S^\times:|t|_S=1\}\).
The section \(\ell_x\) has finite components one and complex
components \(x^{1/[F:\Q]}\). Use the self-dual additive character
\(\mathbf e\) and measures of H, \S3, and put
\(g_b(k)=\sum_{d\bmod b}\chi_b(d)\mathbf e(kd/b)\).
The two sums are defined by
\begin{align*}
 B_{m;D'}(Z')&=
 \sum_{\substack{c\ \sfq,\ n\\ D'\mid cn^3}}
 \frac{\gamma_2(c)\vartheta(cn^3)\chi_{cn^3}(m)}
      {q_c^{1/2}q_n}\,P_G(q_cq_n^3/Z'),\\
 I_{\psi;D'}(X',Y',Z')&=
 \int_{T_0/\Gamma}\frac1{Y'}\sum_b
 \frac{W_1(q_b/Y')}{\sqrt{q_bX'}}
 \sum_{m\in\mathcal O_{F,S}}q_b^{-1/2}g_b(-m)
 W_0\left(\frac{m}{t_0\ell_{q_bX'}}\right)B_{m;D'}(Z')\dd t_0 .
\end{align*}
Here \(\gamma_2\) is the normalized cubic Gauss sum, \(\sfq\)
means squarefree, and \(n\) may meet \(c\). In particular the mark
is not restricted to the squarefree part. The additive support
excludes \(m=0\).

\begin{prop}\label{prop:direct}
For every \(\eps>0\), \(\cI(Z)\ll_\eps Z^{1/5+\eps}\) as \(Z\to\infty\).
\end{prop}
\begin{proof}
For the first term, sum in \(\p\) \emph{inside} the row norm of \(B\).
This is the sum of H (3.20) with empty puncture. Equivalently,
in H (4.18) take \(f=1\), trivial \(\rho\) and
\(\nu=\ol G\psi\). Indeed \(a_0(c)=\ol\Lambda(c)\gamma_2(c)\)
and the additional \(\ol\Lambda(n)^3\) in that formula supplies
the same character on \(n^3\). Rows \(m\) have only finitely
many unit sectors above an ideal. A mark dividing \(m\) gives
zero on the original sum and stays excluded during reflection.
The additive row scale is \(X_0Y=Z^{4/5}\) and the completed
length is \(ZP=Z^{6/5}\).
One may first separate the normalized prime coordinate \(Q/P\)
in \(W(Q/P)P_G((q_cq_n^3/(ZP))/(Q/P))\) by logarithmic Fourier
inversion. The prime coefficient is independent of the row and
bounded, with \(\ol{\psi(\p)}\) included.
On annuli of the completed variable with ratio \(2^k\) to \(ZP\),
the other profiles, at any fixed seminorm order, are bounded
by \(O_A(2^{-A|k|})\) for all \(A\) with arbitrary polynomial decay
in the Fourier parameter. This follows by differentiation of
the Gaussian and of the compact prime cutoff. We can discard
\(|k|>\eps_0\log_2 Z\) by absolute summation with large \(A\).
For the other annuli the exponent \(6/5\) changes by at most
\(\eps_0\). The same separation for \(W_0\) in \(q_b/Y\)
gives H's additive polynomial (3.33) times \((X_0Y)^{-1/2}\)
and a bounded compact row profile. These separations use common
Fourier measures before the row norm, as in H, \S6.5.

We verify the changed lengths in H, Lemma 4.8. Denote there the
powerful row exponent by \(\omega\), the remaining squarefree
row exponent by \(r\), the active ordinary radical by \(A_0\), and
the active mark by \(l\in\{0,1/5\}\). There is no extra label or
puncture. Thus
\[
 \omega+r\le4/5,\qquad 2A_0\le\omega,\qquad
 N_0\le A_0,\qquad S_0,B_0\ge0 .
\]
Indeed each prime of the frozen radical has valuation at least
two in the powerful part, and \(N_0\) uses a subset of that
radical. We suppress \(O(\eps_0+1/\log Z)\) in these affine
inequalities and allow it at the end. With dual squarefree
and cube exponents \(v,b\ge0\), put
\[
 T_d=2r+2A_0+2l-6/5-N_0-3B_0,\qquad
 u_0=\min\{v,l,(v+l)/3\}.
\]
H (4.19)--(4.20) bounds the squared norm on this block by
\(Z^{E+\eps_0}\), with
\begin{equation}\label{eq:low}
 E=\frac\omega2+\max\{r,v+b\}-S_0-B_0+l-u_0-b
                        -\tfrac12(T_d-v-3b)_+ .
\end{equation}
In fact H, Lemma 4.7, contributes
\(\max\{r,v+b\}+b+\max\{v,l,2(v+l)/3\}\), with both the
mark--row and mark--cube coprimality conditions. The last maximum
is \(v+l-u_0\). The remaining squared coefficient has exponent
\(-v-2b-S_0-B_0\), since the mark weight is already inside that
lemma. Adding the frozen row count \(\omega/2\) and the squared
kernel bound from H (4.24) gives \eqref{eq:low}.
Blocks with \(v+3b>T_d+\eps_0\) have arbitrarily small total
contribution by the tail assertion of the lemma. On the rest,
\(v+b\le T_d\le r\) up to the allowed errors, since
\(r+2A_0+2l\le6/5\).
For \(\omega\ge2/5\), \(E\le4/5-\omega/2+l\le4/5\).
For \(\omega\le2/5\), use
\[
 u_0+b+\tfrac12(T_d-v-3b)_+\ge \min\{l,T_d/3\},
 \qquad T_d\ge2r+2l-6/5-3B_0 .
\]
If \(u_0\ne l\), the first inequality follows from \(u_0\ge v/3\).
It follows that
\[
 E\le \max\left\{\omega/2+r,\ \omega/2+(r+l+6/5)/3\right\}
   \le\max\{4/5,\ 11/15+\omega/6\}\le4/5 .
\]
After the logarithmically many subdivisions and the profile
integrals, the squared row norm is \(O_\eps(Z^{4/5+\eps})\).
All losses above can be reduced in terms of \(\eps\).

For the additive part H, Proposition 3.8, applies with
\(Q_0=X_0Y,\ P_a=Y^2/Q_0=1\), giving squared norm
\(O_\eps(X_0 Z^\eps)\) up to the polynomial in the separating
frequency. Its integral is finite by the rapid profile decay.
Cauchy--Schwarz on the actual row box gives
\((X_0Y)^{-1/2}X_0^{1/2}Z^{2/5+\eps}=Z^{1/5+\eps}\).

For the second term of \eqref{eq:probe}, fix \(\p\) first. Both
new lengths are \(\asymp Z^{1/5}\). H, Corollary 4.9, at row
exponent \(2/5\), completed exponent one and no extra masks,
gives squared norm \(O_\eps(Z^{2/5+\eps})\).
The same Gram estimate now gives \(O_\eps(Z^{1/5+\eps})\)
for the additive squared norm. The cost per prime is
\(O_\eps(Z^{1/10+\eps})\) before \(Q^{-3/2}\), and
\(\sum_{Q\asymp P}Q^{-3/2}\ll P^{-1/2}=Z^{-1/10}\).
This accounts for the full subtraction.
\end{proof}

\section{Local factors and the finite-order estimate}\label{sec:local}

\paragraph{Calibration of the phase.}
At a good prime write \(\chi\) for the sextic symbol, \(\gamma_j\)
for its \(j\)-th power Gauss sum divided by \(\sqrt Q\), and
\(J\) for the Jacobi sum. The number of solutions of
\(4x(1-x)=y\) is \(1+\chi^3(1-y)\). Hence
\[
 J(\chi,\chi)=\ol{\chi(4)}J(\chi^3,\chi),\qquad
 \frac{\gamma_1^2}{\gamma_2}
   =\ol{\chi(4)}\frac{\gamma_3\gamma_1}{\gamma_4}.
\]
Since \(\gamma_2\gamma_4=1\) and
\(\gamma_2^3=-\Lambda(\p)\), we get
\[
 G(\p)=\ol{\chi(4)}\gamma_3,\qquad
 \gamma_1\gamma_2\vartheta(\p)=-\psi(\p).
\]
This fixes the conjugation in the marked calculation.

\paragraph{The three Mellin variables.}
For a Fourier frequency \(ur^6\) use \(u\) as in
Section~\ref{sec:count}. The Mellin identity of H (6.4)--(6.6)
applies before lengths are fixed. For clarity set
\[
 \cM(z)=\int_{F_S^\times}\widehat W_0(y)|y|_S^z\dd^\times y,\qquad
 \Phi(s,w,z)=\ee^{(s+z-1)^2}\cM(z)\widehat W_1(w).
\]
The transform of \(W_0\) in this integral is additive.
On positive compact real strips in \(z\), \(\cM\) is holomorphic
and rapidly decreasing vertically by the fixed local test bounds.
The product \(\Phi\) has integrable decay of every polynomial
order jointly in the three heights, since it has Gaussian decay
in \(\im(s+z)\).
The contribution of row \(u\) to \(\cI\) equals
\begin{equation}\label{eq:row}
 \frac{1}{(2\pi\ii)^3}\iiint
 X_0^{1/2-z}Z^{s+z-1}Y^{w-1}q_u^{-z}\Phi(s,w,z)
 \ZZ(6z)\frac{\LL(w,\chi_u)}{\LL(s,\xi_u)}
 \cH_{u,Z}(s,w,z)\dd z\dd w\dd s .
\end{equation}
Initially \((\re s,\re w,\re z)=(4,4,2)\), in absolute convergence.
In the marked term \(ZQ\) supplies \(Q^{s+z-1}\).
In the rescaled term
\(Q^{-3/2}Q^{z-1/2}Q^{1-w}=Q^{z-1-w}\).
Consequently, denoting the local series and its marked part by
\(P_\p\) and \(P_\p^*\) as in H, \S6.3, put
\begin{align}
 V&=Q^{-6z},\quad W_\p=\chi_u(\p)Q^{-w},\quad
 D_\p=\xi_u(\p)Q^{-s},\quad E_\p=\vartheta(\p)^6 Q^{4-6s} V ,
       \notag\\
 J_\p&=\frac{(1-V)(1-W_\p)}{1-D_\p},\quad
 H_\p=J_\p P_\p,\quad
 G_\p=J_\p\big(\ol{\psi(\p)}Q^s P_\p^*-Q^{-w}P_\p\big),
       \notag\\
 \cH_{u,Z}&=\sum_{\p\notin S} W(Q/P)Q^{z-1} G_\p
                  \prod_{\mathfrak l\notin S,\ \mathfrak l\ne\p}H_{\mathfrak l}.
                 \label{eq:correction}
\end{align}
In particular, this expression never divides by a local correction
that might vanish.

\begin{lem}\label{lem:local}
Fix \(0<\eta<1/100\). For
\(\sigma=\re s\ge1/2+\eta,\ t=\re w\ge1/2+\eta,\
 v=\re z\ge v_0=17/50\),
\begin{align}
 H_\p&=1+O(Q^{-1-c_\eta}),\quad
 G_\p+\ol{\chi_u(\p)}H_\p=O(Q^{-1/2}) &&(\p\nmid u),\label{eq:good}\\
 H_\p&=O(1),\qquad G_\p=O(Q^{1/2}) &&(\p\mid u) .\label{eq:bad}
\end{align}
Here \(c_\eta>0\). The estimates hold uniformly in the heights.
The unselected product, with any one factor omitted or none,
is \(O_{\eta,\eps}(q_u^\eps)\).
\end{lem}

\begin{proof}
We first bound the marked part at \emph{every} row prime from
the local sum in H (6.4). Let \(j=\operatorname{ord}_\p(u)\le5\),
\(e=0,1\) be the valuation in \(c\), \(l\) that in \(n\),
\(k\) that in the additive ideal and \(m\) that in \(r\) in the
frequency \(ur^6\). Set \(d=e+3l>0,\ j'=j+6m\).
In H (6.6), before the finite transform, the scalar exponent of
\(Q\) is
\[
        -(\sigma+1/2)e-(1+3\sigma)l-tk-6vm .
\]
For \(k=0\) the remaining sum is a Gauss sum modulo \(\p^d\)
of character exponent \(d\) at valuation \(j'\).
For \(k=1\) one needs \(j'\ge1\), and obtains \(Q^{1/2}\) times
the absolute Gauss sum with exponent \(d-1\) at valuation \(j'-1\).
Indeed, at a unit \(x\) of the inner Gauss sum the other sum is
the Gauss sum of \(\chi\) at \(-x\), contributing
\(\sqrt Q\,\gamma_1\ol{\chi(-x)}\). For \(k>1\) varying the last
digit of the outer unit preserves its character and the congruence
in H (6.4), while summing a nontrivial additive character.

Every surviving transform therefore has \(k\le1\),
\(j'-k\ge d-1\) and magnitude at most \(Q^{k/2+d-\Delta/2}\), where
\(\Delta=1\) if \(6\nmid d-k\) (only \(j'-k=d-1\) is possible).
If \(6\mid d-k\), the sum over units is a Ramanujan sum even
for this trivial power. It has magnitude \(Q^{d-1}\) at equality
and \(Q^{d-1}(Q-1)\) above it. Take \(\Delta=2,0\), respectively.
In all cases
\[
                l-\Delta\le2m .
\]
Indeed \(d\le6m+6\). If \(l=2m+2\) then \(d=6m+6\),
\(j=5,\ k=0\) and \(\Delta=2\). If \(l=2m+1\), then \(d-k\)
is \(2,3\) or \(4\) modulo six. Lower \(l\) are automatic.
Thus the exponent after the finite transform satisfies
\begin{align*}
 \tfrac12(l-\Delta)-6vm-(\sigma-\hh)d-(t-\hh)k
      &\le -(6v-1)m-(\sigma-\hh)d.
\end{align*}
There are \(O(m+1)\) possibilities at each \(m\). This proves
\(P_\p^*\ll Q^{1/2-\sigma}\) since \(6v-1\ge26/25\).
At \(j>0\) we have \(D_\p=W_\p=0\) and
\(P_\p=(1-V)^{-1}+P_\p^*\), proving \eqref{eq:bad}.

At \(j=0\) the only marked term with \(m=0\) has
\(d=1,\ k=0\). It is \(-D_\p\) by the calibration, including
the factor \(\ol{\chi_u(\p)}\) from the unit frequency.
Abbreviate \(D_\p,E_\p,W_\p\) by \(D',E',W'\) and put
\(R_\p=P_\p^*+D'\). The preceding tail gives
\(Q^\sigma|R_\p|\ll Q^{-27/50}\). For use also on the
principal row, H (6.11) gives the exact expression
\[
 P_\p=\frac1{1-V}+\frac{W'}{1-W'}+P_\p^*,\qquad
 P_\p^*=\frac{E'}{1-E'}\left(\frac{1-Q^{-1}}{1-V}+W'\right)
   -\frac{D'}{1-E'}\left(1+\frac{(Q-1)W'V}{1-V}\right).
\]
Consequently
\[
 H_\p-1=\frac{D'(V+W'-VW')-VW'+(1-V)(1-W')R_\p}{1-D'} .
\]
Here \(|R_\p|\ll Q^{-1.04}\), \(|D'W'|\le Q^{-1-2\eta}\)
and \(J_\p=1+O(Q^{-1/2})\). In \(G_\p\) the leading product is
\(-\ol{\psi(\p)}Q^s D'=-\ol{\chi_u(\p)}\). This proves
\eqref{eq:good}. Normal convergence off \(u\) and the ideal
divisor bound on its support prove the product estimate.
\end{proof}

\subsection{The two uses of finite-order ERH}
For a primitive nonprincipal finite-order character \(\chi\) of
conductor norm \(\ll U\) over this fixed field, finite-order ERH
and nonvanishing on the line one imply, for \(\re w\ge1/2+\eta\),
\begin{equation}\label{eq:little}
 |L_F(w,\chi)|+|L_F(w,\chi)^{-1}|
    \ll_{\eta,\eps} (U(3+|\im w|))^\eps .
\end{equation}
Here is the local argument, which will also apply to the infinite-order
denominator on zero-free rectangles. Suppose a nonprincipal fixed-type
Hecke function has no zero in
\(\re s>a,\ |\im s-t_0|\le2\), with \(1/2\le a\le1\).
Choose the Euler determination of \(\log L\) at \(2+\ii t_0\).
On the disk of radius \(2-a-\eta/4\) there, its real part is
\(O(\log(3U(3+|t_0|)))\) by the usual polynomial upper bound.
Borel--Carath\'eodory on radius \(2-a-\eta/2\) gives that
bound for its modulus. On radius \(1/2\) the Euler product gives
\(O(1)\). Hadamard's three circles on radius \(2-a-\eta\)
gives \(O_\eta((\log(3U(3+|t_0|)))^{1-c})\), with
\(c=c(\eta)>0\) uniform in \(a\). Exponentiation bounds both
the function and its reciprocal at \(\sigma+\ii t_0,\ \sigma\ge
a+\eta\), using absolute convergence farther right. Fixed deletions
are harmless there. This proves \eqref{eq:little} and its local version.

The second application is to the actual marked prime. For a
nonprincipal row \(q_u\asymp U\) and \(v_0\le v=\re z\le2\),
\begin{equation}\label{eq:prime}
 \sum_{\p\notin S}W(Q/P)Q^{z-1}\ol{\chi_u(\p)}
       \ll_{\eta,\eps} P^{v-1/2+\eta}U^\eps(3+|\im z|)^A .
\end{equation}
Indeed, use the log derivative of the primitive finite character
\(\ol{\chi_u}\) with the annular test
\(W(y)y^{z-1}/\log(Py)\), extracting \(P^{z-1}\).
Cauchy's estimate for the analytic logarithm just bounded gives
a logarithmic conductor and height bound for the log derivative
on \(\re s\ge1/2+\eta\), using a smaller margin first.
Move the Mellin line from two to \(1/2+\eta\).
The transform decays to arbitrary fixed order with polynomial
dependence on \(\im z\). The terms of exponent at least two cost
\(O(P^{v-1/2}\log^2(2P))\) by ideal counting, before absorption
of small powers. The original zeros at \(\p\mid u\) agree with the
ramification of the primitive character. Omitting \(S\) changes
only a fixed set. This proves \eqref{eq:prime}, after starting
with a slightly smaller margin if needed.

Insert \eqref{eq:good} in \eqref{eq:correction}, factoring
\(\prod H_{\mathfrak l}\) out of just the main prime sum.
The off-\(u\) error costs \(O(P^{v-1/2}U^\eps)\).
On \(u\), \eqref{eq:bad} costs the same up to a further divisor
loss since only primes dividing \(u\) occur. We conclude on the
box of Lemma~\ref{lem:local}, \(v\le2\), for every \(u\ne1\),
\begin{equation}\label{eq:finite}
 |\LL(w,\chi_u)\cH_{u,Z}(s,w,z)|
     \ll_{\eta,\eps} U^\eps P^{v-1/2+\eta}
          (3+|\im w|+|\im z|)^A .
\end{equation}
The power of \(U\) is arbitrarily small by splitting the preliminary
loss. The character \(\xi_u\) has not entered either application
of finite-order ERH.

\section{Summing the nonprincipal rows}\label{sec:high}

\begin{prop}\label{prop:high}
The sum of \eqref{eq:row} over \(u\ne1\) is
\(O_\eps(Z^{1/5+\eps})\) for every \(\eps>0\).
\end{prop}
\begin{proof}
For a dyad \(U\le q_u<2U\) put \(d=\log U/\log Z\).
First place \(w\) on \(1/2+\eta\) and \(z\) on the line
\begin{equation}\label{eq:choice}
 v=\begin{cases}
  17/50,&U\le Z^h,\\
  2,&U>Z^h .
 \end{cases}
\end{equation}
These moves at \(\re s=4\) cross no pole. We keep \(z\)
to the right of \(1/6\). The choice for the tail will make
the dyadic bound summable without a cutoff loss.

For each integer \(k\) and row \(u\) let \(a_{u,k}\) be the maximum
of \(1/2\) and the real parts of zeros of \(\LL(s,\xi_u)\) with
\(\im s\in[k-2,k+3]\) and \(\re s\ge1/2\). For \(k\le\im s\le k+1\)
move the vertical segment to
\begin{equation}\label{eq:stair}
                   \re s=a_{u,k}+\eta .
\end{equation}
The rectangle swept is zero-free. The horizontal joins of adjacent
rectangles cancel on the common part, leaving only the segment
between their new abscissas. At its height the interval of radius
two lies in both enlarged intervals. Thus the local version of
\eqref{eq:little} holds there, and throughout each swept rectangle,
with \(U^\eps(3+|k|)^\eps\) on the right. One may first do the
construction on finitely many consecutive segments. The two end
joins vanish in the limit by the joint rapid decay of \(\Phi\).
This procedure uses no bound for the reciprocal on the unshifted
part of an infinite line inside the critical strip.

Sort the \(a_{u,k}\)'s into intervals of length at most \(\eta\)
with left endpoints \(a\) starting at \(1/2\). At a horizontal
join charge its magnitude to the larger of the two abscissas
and use the local reciprocal bound from the smaller one.
For a given \(a\) the number of rows is at most
\[
      O_{\eps_1}\big(U^{R(a)+\eps_1}(3+|k|)^A\big),
      \qquad R(a)=1-\tfrac23\delta,\qquad \delta=2a-1 .
\]
For \(a>1/2\) this follows from Lemma~\ref{lem:density} with
\(T=|k|+4\), also allowing the preceding interval. For \(a=1/2\)
use the total count. The bounded rows of exterior norm one other
than the principal row satisfy the same bound with \(U=1\).
They have nonprincipal finite numerator and genuine angular denominator.

Now apply \eqref{eq:finite} and the reciprocal bound to each
segment. All polynomial height factors are summable against \(\Phi\)
after integration over the other two heights. For instance, before
including these factors the \(Z,U\) powers are bounded by
\[
 X_0^{1/2-v} Z^{a+2\eta+v-1} Y^{-1/2+\eta}
        P^{v-1/2+\eta} U^{R(a)-v+O(\eps_1)} .
\]
Thus the exponent in base \(Z\), apart from
\(O(\eta)+O(\eps_1)d\), is
\begin{equation}\label{eq:cost}
      E(d,\delta;v)
         = a-1-\tfrac1{10}+hv+d\big(1-\tfrac23\delta-v\big).
\end{equation}
At \(d=h=4/5\) this is \(1/5-\delta/30\) for either line.
At \(d=0,\ v=17/50\), it is
\(-41/125+\delta/2\le43/250<1/5\).
Linearity in \(d\) suffices up to \(h\), including a possible
negative slope. Beyond \(h\) the slope at \(v=2\) is at most
\(-1\). Hence the tail is geometric even after the small \(U\)-loss.
Choose \(\eta,\eps_1\) sufficiently small for the prescribed
\(\eps\), and absorb the \(O(\log Z)\) dyads up to \(Z^h\).
All row sums were finite on a dyad. The original absolute
expansion and the summable new bounds justify reassembling them.
\end{proof}

\section{Principal row and continuation}\label{sec:principal}

Write
\[
 B=\sup\left(\{1/2\}\cup
    \{\re\rho:\LL(\rho,\psi)=0,\ 1/2\le\re\rho\le1\}\right).
\]
We show \(B\le13/15\). Suppose \(B>13/15\).
This is the supremum for the \emph{one} lifted target.
Let \(b=B+10^{-4}\). For the principal row move \(s\) to \(b\)
and \(w,z\) to \(19/20,33/200\), respectively. The reciprocal
on the new \(s\)-line is bounded by a fixed height polynomial by
the disk argument above. The product in \eqref{eq:correction}
is normally convergent on this box. Indeed
\(|E_\p|\le Q^{-2.19}\), \(|D_\p W_\p|\le Q^{-109/60}\),
and \(|V|\le Q^{-0.99}\). The formula for \(H_\p-1\) in
Lemma~\ref{lem:local} gives \(H_\p=1+O(Q^{-1.8})\)
and \(G_\p=O(1)\). Hence \(\cH_{1,Z}\ll P^{\re z}\).
The only residues crossed are at \(w=1,\ z=1/6\).
Each remaining integral after both moves has exponent at most
\[
 C(b)-\min\left\{\tfrac25(1-19/20),
              \tfrac45(1/6-33/200)\right\}
                 = C(b)-1/750 .
\]
In this comparison \(1-2/5+1/5=h\) is the full coefficient
of \(\re z\). One must include the marked length when moving \(z\).
The fixed zeta functions on the new lines have polynomial growth.

At the double residue put
\(H_\psi(s)=\prod_{\p\notin S} H_\p(s,1,1/6)\).
H (6.14)--(6.16) give, with \(v'=Q^{-1}\),
\(D'=\psi(\p)Q^{-s}\), \(E'=\vartheta(\p)^6 Q^{3-6s}\),
\[
 H_\p=\frac{(1-v'^2)(1-v'E'-(1-v')D')}
                {(1-E')(1-D')},\qquad
 \frac{G_\p}{H_\p}=-1+O(Q^{-\re s})\quad(\re s\ge3/4).
\]
The numerator does not vanish for \(\re s>1/2\) by the
strict triangle inequality. Since \(H_\p-1\ll
Q^{-2}+Q^{-1-\re s}+Q^{3-6\re s}\), the product is nonzero and
holomorphic for \(\re s>2/3\).
Write
\[
 c_*=\tfrac16(\res_{w=1}\ZZ(w))^2\cM(1/6)\widehat W_1(1)\ne0,
 \qquad \cN(Z)=P^{-1/6}\sum_{\p\notin S}W(Q/P)Q^{-5/6}.
\]
The prime ideal theorem gives \(\cN(Z)\asymp1/\log Z\).
The \(s\)-power at the residue is
\[
 X_0^{1/3} Z^{s-5/6}P^{1/6}=Z^{s-2/3}.
\]
Dividing \(-\cI(Z)\) by \(c_*\cN(Z)\), the main part of this
residue is
\begin{equation}\label{eq:signal}
 f(Z)=\invM\int_{(2)} Z^{s-2/3}
        \ee^{(s-5/6)^2}\frac{H_\psi(s)}{\LL(s,\psi)}\dd s .
\end{equation}
Indeed one may restore the line from \(b\) to two in this term.
The marked approximation on the line \(b\) costs
\(O(Z^{C(b)}P^{-b})\) after normalization, by the positive
weights defining \(\cN\). Thus Propositions~\ref{prop:direct}
and~\ref{prop:high} imply
\begin{equation}\label{eq:f}
              f(Z)\ll_\eps Z^{1/5+\eps}+Z^{C(B)-1/1000} .
\end{equation}
The factor \(O(\log Z)\) in the single residues fits since
\(1/750-10^{-4}>1/1000\).

As \(Z\downarrow0\), moving \eqref{eq:signal} to the right gives
decay faster than any fixed power. Therefore the Mellin integral
\(\int_0^\infty f(Z)Z^{2/3-s}\dd Z/Z\) is holomorphic on
\[
                   \re s>\max\{13/15,B-1/1000\}.
\]
On the line two, Fourier inversion in \(\log Z\) gives
\[
 \LL(s,\psi)\int_0^\infty f(Z) Z^{2/3-s}\frac{\dd Z}{Z}
      = \ee^{(s-5/6)^2} H_\psi(s).
\]
Both sides are holomorphic in the indicated half-plane, so this
identity extends throughout it. The right side is nowhere zero.
Since the boundary is strictly below \(B\), this contradicts
the definition of the supremum. No rightmost zero is required.

The quadratic extension \(F/K\) gives
\(L_F(s,\psi)=L_K(s,\lambda)L_K(s,\lambda\chi_{F/K})\)
by abelian factorization, or the same equality off fixed Euler
factors. Neither factor has a pole, since both have the same
nonzero angular type. Deleted unitary Euler polynomials have
no zero in \(\re s>0\). This proves the asserted strip downstairs.

\section{Return to the signed pairs}\label{sec:return}

\subsection{Both moments and the atom at zero}
Let \(T_H=\ind_{\{0,\ldots,H-1\}}*\ind_{\{0,\ldots,H-1\}}\)
on the integers. Write \(c_r=0\) off zero and the split primes
of Section~\ref{sec:integer}. For \(0\le d\le H\), summing the
two linear pieces of the triangle gives
\[
 \sum_n T_H(n)T_H(n+d)
    =(2H^3+H)/3-Hd^2+(d^3-d)/2 .
\]
Indeed the sum is
\(2\sum_{k=1}^{H-d} k(k+d)+
\sum_{k=1}^{d-1}(H-k)(H-d+k)\) for \(d\ge1\),
and \(H^2+2\sum_{k=1}^{H-1}k^2\) for \(d=0\).
The total mass \(\sum_r c_r=0\) cancels the constant.
The quadratic part uses
\(\sum_{r,s}c_rc_s(r-s)^2=-2S_1^2\).
The cubic-minus-linear pairs with \(s=0<r\) contribute
\(c_0(S_3-S_1)=-S_0(S_3-S_1)\). Writing
\(\cE(X)=\sum_n|v_n|^2\), we obtain
\begin{equation}\label{eq:balance}
  v_n=\frac{1}{DH^2}\sum_r c_r T_H(n-r),\qquad
  \mathcal U(X)=D^2H^4\cE(X)=1024X^{10}\cE(X).
\end{equation}
The following estimate is applied to this full convolution.

Put \(h_0(y)=\max(0,\min(y-1,(4-y)/2))\) and
\(\tau(t)=\max(0,1-|1-t|)\). At \(t=(n+1)/H\),
\[
 Hv_n=\sum_p \frac{j h_0(p/X)A_p}{X^2}
             \big(\tau(t-p/H)-\tau(t)\big).
\]
By \eqref{eq:cm} this is exactly the split first-power part
of the ideal sum
\begin{equation}\label{eq:weighted}
 \begin{aligned}
 \mathcal P(t,X)&=\sum_{\p,k\ge1}(\log\N\p)\lambda(\p)^k
       W_{t,X}\big((\N\p)^k/X\big),\\
 W_{t,X}(y)&=\frac{j y^2 h_0(y)}{2\log(Xy)}
           \big(\tau(t-y/4)-\tau(t)\big)
 \end{aligned}
\end{equation}
with \(W_{t,X}\) extended by zero outside \([1,4]\).
Here and below the ideals are back over \(K\), with no exclusions.
The omitted weight is \(O(\sqrt X)\) in absolute value by Chebyshev
for rational prime squares and \(O(X^{1/3}\log X)\) for higher
powers, including the ramified prime separately. Inert first
powers have norm \(p^2\) and value one. At \(1+\ii\) the value is
\(-1\), and the split \(k\)-th powers give \(2\cos(4k\arg z_p)\).

In the log variable the weight is continuous with a bounded number
of corners and its derivative has uniformly bounded variation.
Thus \(\widehat W_{t,X}(s)\ll(1+|\im s|)^{-2}\) on
\(-1/4\le\re s\le2\) by two integrations by parts, the second
against a finite measure. Mellin inversion against
\(-L_K'/L_K(s,\lambda)\) and displacement to \(-1/4\) give
\[
    \mathcal P(t,X)
        =-\sum_\rho X^\rho\widehat W_{t,X}(\rho)+O(X^{-1/4})
        \ll X^{13/15}.
\]
Zeros are repeated with multiplicity. The usual completed-function
partial fractions give \(O(\log(3+|m|))\) zeros per unit height
interval at \(m\) and \(O(\log^2(3+|m|))\) for the logarithmic
derivative along suitable horizontal edges. On the left line
the functional equation gives logarithmic growth. No trivial
zero or pole is crossed. The absolute zero sum explains why
the endpoint incurs no extra logarithm. Since there are at most
\(3H\) values of \(n\), we have
\[
             \cE(X)\ll X^{2(13/15)-1}=X^{11/15}.
\]
Equation \eqref{eq:balance} proves Theorem~\ref{thm:main}.

\paragraph{A control with the same balance.}
Keep \(|c_p|\) unit copies at each prime and keep the positive
and negative totals. Give the positive signs to the earliest copies
in increasing order of \(p\), splitting at most one prime. This
leaves \(c_0\) unchanged. The resulting energy is \(\asymp X\).
Indeed, as \(j\to\infty\),
\[
 X^{-4}\sum_p |c_p|\delta_{p/X}
   \ \longrightarrow\ \frac{2y^2 h_0(y)}{\pi\log 2}\dd y,
 \qquad c_0=o(X^4).
\]
This follows by partial summation from the split prime density
\(1/2\) and the angular means \(2/\pi\) and zero of
\(|\cos(4\theta)|\) and \(\cos(4\theta)\). For the angular
equidistribution one may use the prime ideal theorem for each
fixed nonzero power of \(\lambda\) and trigonometric approximation.
Thus the positive signs occupy asymptotically half the mass.
Choose \(0<\delta<1/4\) so that less than a third of the limiting
mass lies below \(1+3\delta\). For
\((1+2\delta)X\le n+1\le(1+3\delta)X\), all contributing prime
copies are positive. Already \(\gg_\delta X^4\) copies below
\((1+\delta)X\) each have triangle weight at least \(\delta X\).
The atom at zero costs \(o(X^4)H\). Hence \(|v_n|\gg_\delta1\)
on this interval, while \(|v_n|\ll1\) everywhere by the total mass.
This accounts for the full \(X^{11}\) scale without the Gaussian
assignment.

\subsection{The exponential and the second prime-pair test}
For \(Q=(\N\p)^k\) keep
\[
 T(Y)=\sum_{\p,k\ge1}(\log\N\p)\lambda(\p)^kQ^2\ee^{-Q/Y}.
\]
Its Mellin integral against \(Y^{-s-2}\dd Y/Y\) is
\(\Gamma(s+2)(-L'_K/L_K)(s,\lambda)\) for \(\re s>1\).
The smoothing supplies this Gamma factor. The completion used
for moving the contour is \(\pi^{-s-2}\Gamma(s+2)L_K(s,\lambda)\).
The corresponding shift gives
\[
 T(Y)=-\sum_\rho\Gamma(\rho+2)Y^{\rho+2}
                  +O(Y^{7/4})\ll Y^{43/15}\qquad(Y\ge1).
\]
The entire power sum is used, including every power above \(2\).
No smallness assumption on a subsequence of one smoothing enters.

For a second test, let \(s_p=p/Y-1,\ a(p)=2A_p/p^2\)
for split \(Y<p<2Y\), and let \(w(t)=t^2\ee^{-t}\).
For \(1/2\le\alpha\le1\) put
\[
 K_{pq}=\min(s_p,s_q)(1-\max(s_p,s_q))w(\alpha pq/Y^2),\qquad
 Q_\alpha=\sum_{p,q}a(p)a(q)K_{pq},\qquad
 L_\alpha=\sum_p a(p)^2K_{pp}.
\]
Uniformly in \(\alpha\),
\begin{equation}\label{eq:x4}
 0\le Q_\alpha\ll Y^{26/15}/\log^2Y,\qquad
          -L_\alpha\le O_\alpha=Q_\alpha-L_\alpha
          \ll Y^{26/15}/\log^2Y .
\end{equation}
For a short derivation set \(g(t)=(1+t)^2\ee^{-\alpha t}\) and
\(F_0(t)=\sum_{s_p\le t}a(p)g(s_p)\).
Integrating \(-\partial_u\partial_v(u(1-v)\ee^{-\alpha uv})\)
on \(0<u<v<1\) against
\(\alpha^2\ee^{-\alpha}|F_0(v)-F_0(u)|^2\) gives \(Q_\alpha\).
The differentiated kernel is
\(\ee^{-\alpha uv}(1-\alpha uv+\alpha u(1-v)(2-\alpha uv))\),
between zero and three. Thus \(Q_\alpha\) is bounded by three
times the variance of \(F_0\).

For \(\phi\in C_c^\infty(0,1)\), use the weight
\(V(y)=g(y-1)\phi(y-1)/\log(Yy)\) supported on \(1<y<2\).
Then \(\|V'\|_2+\|V\|_\infty\ll\|\phi'\|_2/\log Y\).
In the explicit formula one has
\(\widehat V(s)=-s^{-1}\int_1^2 V'(y)y^s\dd y\).
The squared suprema of the integral on the unit boxes
\(0\le\re s\le1,\ m\le\im s\le m+1\) sum to
\(O(\|V'\|_2^2)\) by Sobolev in both variables and Plancherel
in \(\log y\), since the derivatives only insert bounded powers
of \(\log y\). The unit-box counts divided by \(1+|m|\)
are square summable. The finitely many central zeros are away
from \(s=0\). Cauchy--Schwarz bounds
\(\sum_\rho|\widehat V(\rho)|\ll\|V'\|_2\), and likewise
the left-line integral after removing \(Y^{-1/4}\).
Removing the nonsplit and higher-power terms as in
\eqref{eq:weighted} now gives
\[
 \left|\int_0^1 F_0(t)\phi'(t)\dd t\right|
       \ll Y^{13/15}\|\phi'\|_2/\log Y .
\]
Density of such derivatives in mean-zero \(L^2\) proves
\eqref{eq:x4}. The diagonal has order \(Y/\log Y\) by angular
equidistribution on an interior subinterval. Whether \(O_1\le0\)
on infinitely many dyadic scales remains undecided.

\section{All unitary Hecke and Weil types}\label{sec:scope}

\subsection{The degree-one assertion over an arbitrary field}
Let \(\eta_0\) be a continuous unitary Hecke character of the
number field \(k\). If \(\eta_0=\chi\nu_{k,t}\) with \(\chi\)
finite order, then \(L_k(s,\eta_0)=L_k(s-\ii t,\chi)\).
Finite-order ERH, classical nonvanishing on the line one and the
Euler product suffice. There is a simple pole at \(1+\ii t\)
exactly when \(\chi\) is trivial.

In all other cases take \(F=k(\zeta_{12})\) and
\(\omega=\eta_0\circ\N_{F/k}\). This abelian extension is totally
imaginary, of degree \(e\le4\) over \(k\). If
\(\omega\nu_{F,-t}\) had finite order \(b\), restriction to the
diagonal ideles of \(k\) would give
\((\eta_0\nu_{k,-t})^{eb}=1\), contrary to our case.
Remove the global norm power of \(\omega\). Choose this character
or its conjugate as \(\psi\) so that at one complex place
the angular order of \(\ol\Lambda\,\ol G\,\psi\) is nonzero.
Indeed at a place with calibrating order \(b_v=\pm1\) and
target order \(k_v\), the two choices have orders
\(k_v-b_v\) and \(-k_v-b_v\), which cannot both vanish.
All relative radial parameters remain, even for a target whose
own angular orders are all zero.

Here is the scope check for repeating the proof over this \(F\).
\begin{itemize}
\item Fix the places in \(S\) for \(F,\psi\) once, as in
Section~\ref{sec:count}. H, Proposition 3.1, supplies the
generators, reciprocity and calibrations over this field.
The characters \(\chi_u\) have conductor norm \(O_{F,S}(q_u)\).
The only principal one is still \(u=1\). No \(\xi_u=\psi\ol{\chi_u}\)
is a norm character, since \(\psi\) is of infinite order modulo
norm powers. In particular every ordinary moment is on H's
nonprincipal set, and no pole appears in the detector.
\item The unmarked inputs \eqref{eq:mom} are stated over any
such \(F\) with the fixed types just chosen. The degree can
change the polynomial strip bounds and the exponent \(C_0\)
in the detector. We choose \(C_0\) before invoking H (4.5).
The finite test orders are then fixed before the Fourier decay
order \(J\). This gives the same row exponent \(1-2\delta/3\).
\item H, Proposition 3.2 and Theorem 3.5, allow precisely the
nonzero period order above and fixed radial parameters. The
arithmetic data in Lemma 4.8 have \(f=1,\rho=1,\nu=\ol G\psi\)
as before. The row count, the Gram estimate, and the kernel
exponent in \eqref{eq:low} are in ideal norms. Extra unit sectors
are finite. The direct bound is still \(Z^{1/5+\eps}\).
\item The local argument uses only \(Q=\N\p\), the valuation,
and the sextic calibration over a residue field. The finite-order
estimates apply over \(F\). The polynomial dependence on the three
heights is integrable for each fixed degree.
In Section~\ref{sec:principal} take \(B\) for this single
\(\psi\). Thus \eqref{eq:f} gives the same contradiction if
\(B>13/15\), with no supremum over varying fields or characters.
\end{itemize}
Conjugation reflects the ordinate and a global norm power
translates it, so the result holds for \(\omega\) at every height.
With \(S'\) enlarged temporarily to include all ramification
and \(S_F'\) its inverse image, the descent is
\[
 L_F^{S_F'}(s,\omega)=
 \prod_{\chi\in\widehat{\operatorname{Gal}(F/k)}}
         L_k^{S'}(s,\eta_0\chi).
\]
At Frobenius of order \(f\) each \(f\)-th root occurs \(e/f\)
times, proving the identity in absolute convergence. Continue
meromorphically. Every factor here is entire since \(\eta_0\)
is of infinite order modulo norm powers. Hence a downstairs
zero would persist upstairs. The removed unitary factors are
nonzero for \(\re s>0\). This proves a common half-plane,
with no assertion of a common implied constant.

\subsection{Signed induction and the pole multiplicities}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:weil}]
We give the transfer from H, \S\S9.1--9.2, to record the effect
of negative multiplicities. The unitary induction formula of H,
Lemma 9.1, gives finite extensions \(k_j/k\), unitary Hecke
characters \(\eta_j\) and integers \(n_j\), of either sign, with
\[
 [r]=\sum_j n_j
       [\operatorname{Ind}_{W_{k_j}}^{W_k}\eta_j].
\]
In brief, factor through a relative Weil group as in H, \S9.1,
and apply \cite[Lemmas 2.2--2.3]{langlands}. Each inducing
quasicharacter is a unitary character times a real norm power.
The norm power extends to \(W_k\) and thus factors out of
induction. The induced unitary part is unitary by the coset
inner product. A nonzero real power makes each constituent
nonunitarizable, as seen from the moduli of the eigenvalues
on an element of norm greater than one. Projection on the
unitarizable irreducible classes therefore leaves the displayed
identity.

Omit temporarily all ramified primes. The cycles of a Frobenius
on the induced space give the Euler factors over \(k_j\), with
cycle lengths the residue degrees. If \(S_j'\) lies over \(S'\),
this gives after continuation
\[
 L_k^{S'}(s,r)=\prod_j L_{k_j}^{S_j'}(s,\eta_j)^{n_j}.
\]
In the asserted half-plane, off the line one, every factor
and its reciprocal are holomorphic and nonzero. On that line
the degree-one result and Frobenius reciprocity give
\begin{align*}
 \operatorname{ord}_{1+\ii t} L_k^{S'}(s,r)
   &=-\sum_j n_j\,\ind_{\eta_j=\nu_{k_j,t}}\\
   &=-\sum_j n_j\dim\operatorname{Hom}_{W_{k_j}}
              (\nu_{k,t}|_{W_{k_j}},\eta_j)\\
   &=-\dim\operatorname{Hom}_{W_k}(\nu_{k,t},r).
\end{align*}
Here \(\nu_{k,t}|_{W_{k_j}}=\nu_{k_j,t}\).
The last expression is nonpositive. Even at a ramified prime
Frobenius acts unitarily on inertia invariants, so reinstating
the factor preserves the order for \(\re s>0\).
\end{proof}

\section{A limit of the length comparison}
One can see a limitation already in the cost of the full row count
near \(\re s=1/2\). Write general lengths \(Z^x,Z^y,Z^l\)
for \(X_0,Y,P\), let \(M=x+y\), and take \(y\ge x\).
The principal exponent is \(s-(5-2x-l)/6\) and the row transition
is \(1-x+l\). In the range \(M+l\le1\), even if the reflected
squared norm costs just \(Z^M\), the Gram and Cauchy estimate
using \(P_a^{1/6}\) has comparison exponent
\[
            \beta_{\rm dir}=\frac56+\frac{M}{12}-\frac{l}{6}.
\]
Using \eqref{eq:finite} and the full count at \(a=1/2\) at the
transition gives the second comparison exponent
\[
            \beta_{\rm row}=\frac43+\frac l3-\frac{2M}3+
                       \frac{y-x}{6}.
\]
Their convex combination
\[
 \frac45\beta_{\rm dir}+\frac15\beta_{\rm row}
       =\frac{13}{15}+\frac{1-M-l}{15}+\frac{y-x}{30}
\]
is at least \(13/15\). Equality in the maximum requires the
lengths in \eqref{eq:geometry}. This limits this pair of estimates
in the stated range only. It gives no lower bound on the actual
angular sum. A further step could aim at cancellation between
distinct nonprincipal rows at the transition, before summing
absolute values.

\paragraph{Reproducibility and provenance.}
The ancillary Python scripts use the standard library. Running
\texttt{check\_arithmetic.py}, \texttt{check\_fourier.py} and
\texttt{check\_lengths.py} in the same directory reproduces
the three JSON files. The first computes \(\mathcal U(X)\)
both by prefix moments and by independent convolution, for
\(1\le j\le17\). At \(j=17\), \(\cE(X)\) is \(0.2064536\ldots\)
for the Gaussian signs and \(12131.7223\ldots\) for the permutation.
The scripts also check local coefficients by reduction in finite
fields and compare the auxiliary exponents by rational arithmetic.
These finite checks do not certify the analytic estimates.

Zhongpai Gao directed the research, including the signed prime-pair
question and the comparison with Liu. OpenAI Codex (GPT-6) developed
the argument, wrote the text and performed internal checks.
Some parts of the contribution have been checked and understood
by a human.

\end{document}